\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}

\newcommand{\al}{\alpha}

\newcommand{\lam}{\lambda}

\newcommand{\kp}{\mathbin{\dot\cup}}
\newcommand{\pc}[1]{\textnormal{[P#1]}}
\newtheorem{lemma}{Lemma}

\title{Proof Strategies for the Ramsey Number $R(3,6)=18$:\\A Survey of Local Configurations, Neighbourhood Labelling, and Counting Methods}
\author{Wang Mite\\\small Independent researcher, China}
\date{Version 1.0 \quad 15 December 2026}
\begin{document}
\maketitle
\begin{abstract}
The value $R(3,6)=18$ is classical, but its upper bound admits substantially different proof strategies. Starting with the reduction to a hypothetical five-regular counterexample, we compare single-root neighbourhood labels, edge-rooted matchings, two-block capacity constraints, small forcing configurations, quotient graphs and double counting. We review classical arguments and recent public Lean proofs, distinguish common lemmas from different completions, and present independently developed arguments with qualified component-level attribution. The objective is not a new Ramsey number or the first formalization, but a revisable account of reusable proof mechanisms and their relationships.
\end{abstract}
\section{Scope and attribution}
We use red for graph edges and black for nonedges; a black clique is an independent set. The seventeen-vertex lower bound is classical; explicit examples are available in the McKay catalogue \cite{mckay} and in \cite{gy,sob,kru}. K\'ery's 1964 result is credited in Radziszowski's survey \cite{kery,rad}. Sobczyk also records independent early work by Kalbfleisch, Graver and himself \cite{sob,kal}. We consider the eighteen-vertex upper bound, not a new numerical result. In particular, a different implementation, relabelling, or replacement of a shared preliminary lemma does not automatically constitute a new proof family.

We seek to acknowledge prior work for each proof, subargument and substantive intermediate step, not merely complete proofs. Components described as independently developed are supported by our research records; within the public literature, preprints and formalization records examined through 15 December 2026, we have not identified an earlier argument with the same central mechanism, except where specifically acknowledged. This is not a claim of first discovery or absolute originality. If earlier or previously overlooked relevant work is identified, we will promptly acknowledge it, revise the attributions and claims in subsequent versions, and record the changes. Standard graph-theoretic tools are not claimed as discoveries. An internal research date is evidence of an independent research history, not public priority. The numbered component identifiers P01--P58 provide a stable cross-reference for attribution; several identifiers can belong to one proof.

We present mathematically checkable arguments in ordinary notation. Previously public Lean implementations are cited with their status; separate formalization work focuses on the two representative proofs in \cite{paper1}. This survey does not claim independent formal verification of all its arguments, nor require a Lean implementation of every variant. Historical branches not re-audited are explicitly distinguished from proofs supplied here.
\section{Common reductions (L1--L4)}
Let $G$ be a triangle-free graph on 18 vertices with no black six-clique. Write $d$ for red degree and $N$ for red neighbourhood.
\begin{lemma}[L1, classical bounds]\label{L1}
$R(3,3)\le6$, $R(3,4)\le9$, and $R(3,5)\le14$.
\end{lemma}
The first follows by considering the five neighbours in the two colours of any vertex. A nine-vertex counterexample to the second would have red degree at most three and at least three at every vertex (the black neighbourhood has size at most five); the handshake lemma rules it out. In a fourteen-vertex counterexample to the third, red degree is at most four but at least five by the nine-vertex bound.

\begin{lemma}[L2, regularity]
$G$ is five-regular.
\end{lemma}
The red degree lies between four and five by L1. If $d(v)=4$, let $A=N(v)$ and $B$ be the thirteen black neighbours. Every vertex in $B$ has induced degree four: a red degree above four gives a black five-clique there, whereas degree below four leaves nine black neighbours in $B$. A vertex $a\in A$ has at least three red neighbours in $B$. They are mutually black, have four red neighbours within $B$ and are adjacent to $a$, so are black to all three points of $A\setminus\{a\}$. This gives a black six-clique.
\par\noindent\textit{Attribution.} \pc{01--04} These are classical lower-order tools and regularity: see Graver--Yackel Computation I, Sobczyk Lemma 6.1/Theorem 6.2, Cariolaro Claim 1, and Kr\"uger Example 1.1.1 \cite{gy,sob,cari,kru}. The elementary presentation here does not need uniqueness of the thirteen-vertex critical graph.

\begin{lemma}[L3, L4, common neighbours]
For a black edge $xy$ let $\lam(xy)=|N(x)\cap N(y)|$. Then $1\le\lam(xy)\le2$. Every vertex has four black neighbours with $\lam=1$ and eight with $\lam=2$.
\end{lemma}
If $\lam=0$, $N(x)\cup\{y\}$ is black. If $\lam\ge3$, the common black neighbourhood has $6+\lam\ge9$ points and contains a black four-clique by L1. Counting the 20 red two-step paths from a vertex to its twelve black neighbours proves L4. \pc{05--06} See Cariolaro Claim 2 and the equivalent degree distribution in \cite{gy,sob,cari}. Consequently there are 36 black edges of type one, 72 of type two, 45 red edges and 36 red four-cycles (each pair of vertices with two common red neighbours specifies a cycle, counted twice).

\section{The standard single-root labels}
Fix $v$, $A=N(v)$, $B$ its twelve black neighbours, and give $b\in B$ the label $S(b)=N(b)\cap A$. No singleton repeats, as two equal singletons together with the other four coordinates give a black six-clique. No doubleton repeats, since its coordinates would share three red neighbours including $v$. Each coordinate occurs four times; the three absent labels among the fifteen possible ones partition $A$ with sizes $1,2,2$. Write $A=\{a,b,c,d,t\}$ with missing labels $t,ab,cd$, and denote a labelled point by a superscript star when convenient. The eight doubletons form an auxiliary wheel, with hub $t$ and rim $a,c,b,d$. The edges of this wheel are labels, not edges of $G$.
\par\noindent\textit{Attribution.} \pc{07--09} Cariolaro Claims 2--3, Uzikov Section 7, the canonicalization in MrSeizy's public implementation and hrishikeshio's direct missing-label derivation \cite{cari,uzi,h2,hr}. The equivalent layout occurs in our September--October research records but is common groundwork.

\section{Local four-cycle and attachment families}
\subsection{Cariolaro's proof (A1)}
Let $S$ be the four rim coordinates, $P$ their singletons, $T$ the four doubletons containing $t$, and $W$ the four rim doubletons. For any rim edge $ij$, the five vertices $s_i,s_j,p_i,p_j,w$ with $S(w)=\{s_i,s_j\}$ have neither a red nor a black triangle (a black triangle could be augmented by the other three coordinates). Their induced graph is a red five-cycle. In particular $p_ip_j$ is red, so $P$ induces a red four-cycle. No two points of $P$ can have a common external red neighbour: adjacent points by triangle-freeness, opposite points by L3. Every point of $P$ has two remaining red incidences into $T\cup W$, and every target receives at most one; all eight therefore receive one. Each doubleton has two remaining red incidences within the doubletons. Since $T$ is black, these edges saturate the remaining degree of $W$, making $W$ black as well. Each singleton must meet each of $T,W$ in red (otherwise it, the root, and the entire block give a black six-clique). Hence the three matchings from $P$ to $S,T,W$ are perfect. Index these sets by their matched points $p_i$ in cyclic order.

Each $w_1$ has two red neighbours in $S$ and two in $T$, and neither pair includes index 1. The two index sets intersect. An intersection index adjacent to 1 in the $P$-cycle would let $p_i,w_1$ share $p_1,s_i,t_i$, contradicting L3. Thus the only intersection index is 3; relabel by reflection so $w_1$ is adjacent to $s_2,s_3,t_3,t_4$. The unique $T$-neighbour of $s_2$ cannot be $t_2,t_3,t_4$, by triangle-freeness, and hence is $t_1$. Now $p_1,s_2$ share $p_2,w_1,t_1$.
\par\noindent\textit{Attribution.} \pc{09--11} This is Cariolaro's mechanism \cite{cari}, published in 2007 with a 1999 report cited there. The explicit local forcing and three matchings are his; the four-cycle and degree structure also occur in \cite{gy,sob}. The Lean proof by ysanatomic and the Ramsey36 project are implementations of this argument \cite{ysan,zari}.

\subsection{Uzikov's wheel and the zero-common-neighbour completion (A6)}
With the same layout, $P$ has eight remaining red-edge incidences into $T\cup W$. Each target has at most one red neighbour in $P$, by the preceding argument, so every target receives exactly one. Each doubleton has two remaining red edges within $T\cup W$. Since $T$ is black, its eight incidences saturate the eight incidences of $W$; $W$ is also black. Two opposite rim doubletons have disjoint labels and no common red neighbour: none in the coordinates, root or $W$; every point of $T\cup P$ has a rim coordinate in one of the two labels and cannot be red to that doubleton. This contradicts L3.
\par\noindent\textit{Attribution.} \pc{12--13} The wheel and zero-common-neighbour mechanism are Uzikov's \cite{uzi}, Section 7; the global degree balance replaces an invalid pointwise symmetry argument identified in our October 8 reading notes. L2 also replaces the problematic four-degree reduction reported there. The original thesis PDF has not been recovered in the present audit; the reading notes are not a substitute for a fresh page-level check. Sobczyk's earlier $C_4/C_8$ classification is relevant \cite{sob}.

\subsection{Earlier critical-subgraph and change-of-root arguments}
\pc{40--41,58} Sobczyk's Lemma 6.3 and Theorem 6.4 classify the twelve-point twenty-edge neighbourhood, with four degree-four points forming $C_4$ and eight degree-three points forming $C_8$, restricting attachments. Changing the root to a special neighbour gives a new neighbourhood lacking the required $C_8$ \cite{sob}. The original classification includes finite checks, not reproduced here. Kr\"uger \cite{kru}, Example 1.1.1, instead uses the unique extremal graphs at orders thirteen and twelve (the latter denoted BC4): every red four-cycle in the twelve-point graph contains at least two degree-four vertices, while changing to the special neighbour gives an all-degree-three red four-cycle. These are distinct earlier structural mechanisms; their extremal classification is an extra prerequisite.

\section{Explicit six-point witnesses and private neighbours}
\subsection{MrSeizy's H2}
With the standard missing labels $t,ab,cd$, each of the following six-sets has at most the indicated red edge, by the known label incidences and triangle-freeness:
\[
\begin{array}{c|c}
a,d,t,b^*,c^*,bc^*&b^*c^*\\
a,c,t,b^*,d^*,bd^*&b^*d^*\\
a,d,b^*,bc^*,bt^*,ct^*&b^*ct^*\\
a,c,b^*,bd^*,bt^*,dt^*&b^*dt^*
\end{array}
\]
Each indicated edge is forced. Its four distinct targets are mutually black and black to $a,b$, giving a black six-clique. \pc{14} This is the specific chain in MrSeizy's H2 (27 November 2026) \cite{h2}; its finite canonicalization can be replaced by Section 3.

\subsection{Kejriwal and a common forcing principle}
For a missing doubleton $uw$ with both singletons present, take any point $d_0$ whose label $J$ misses $u,w$, $|J|=k$. Every label $ux$ with $x\in J$ exists. The six points consisting of $d_0,u^*$, the $k$ points $(ux)^*$, and the $4-k$ coordinates outside $\{u\}\cup J$ are pairwise black except possibly $u^*d_0$. Therefore this last edge is red. Applying the argument to $u,w$ forces their singletons to share all four points whose labels miss $u,w$, contradicting L3. This is Kejriwal's private-neighbour mechanism (\texttt{exists\_pair}, \texttt{private\_adj}, \texttt{no\_good}) \cite{kej}. Using only $u^*$ and augmenting its four neighbours with $u,w$ instead gives the H2 completion. \pc{15--16} The common lemma is an explanatory comparison, not a claim of new priority.

\subsection{Formalization variants}
\pc{17--18} Oceanswave's PR 163992 (opened 30 November, merged 7 December 2026) gives an edge-number certificate $e(G)\ge45$ for regularity and reuses H2 \cite{ocean}. hrishikeshio's PR 240898 (9 December, publicly available but not merged at the audit date) supplies a theoretical canonicalization and retains the H2-style witness \cite{hr}. The earlier Left to Solve R1 and H1 implementations are recorded in \cite{lts}. A Deldor14 certificate is indexed by Leaps in Bounds \cite{leaps}; its source has not been inspected and is not counted as another mechanism. These statuses are not a claim of independent local Lean builds.

\section{Red-edge matching (Paper I M; A7 variant)}
\pc{19--21} Choose a type-one black edge $uz$ with unique red common neighbour $v$. For red root $uv$ let $C=N(u)\setminus\{v\}$, $D=N(v)\setminus\{u\}$. Each is a black four-set. Every $b\in D$ shares $v$ with $u$, so has at most one red neighbour in $C$, and conversely. The cross edges are a matching with at most three edges since $z\in D$ is unmatched. At most two edges would leave two unmatched points in $D$, giving a black six-clique with $C$. Thus there are exactly three matching edges; call the unmatched $C$-point $a$.

There are eight remaining vertices $W$. The other four red neighbours of $a$ lie in $W$; let $T$ be its four black neighbours there. If $w\in T$ is black to $z$, choose from each matching edge an endpoint black to $w$ (by triangle-freeness). These three endpoints along with $a,z,w$ give a black six-clique. So $T$ is red to $z$, as is $v$. The black five-set $T\cup\{v\}$ together with $a$ gives the contradiction.

\textit{Attribution.} Independently developed in our research, presented in Paper I \cite{paper1}; no earlier same central three-matching and one-sided coverage argument has been identified within the audited scope. L2--L4 and matching techniques are shared tools. The original A7 selected an edge in at most three red four-cycles by averaging $144/45$. A cross-edge graph with at most three edges must be a three-edge matching or deleting at most two vertices leaves six black points. Both unmatched points must meet every residual vertex in red, giving an eight-to-eight exact cover (each has four remaining red edges); no red common neighbour is possible for the unmatched black pair. The later M completion removes one side of this covering argument.

\section{Black-edge capacity (Paper I X; A2)}
\pc{22--25} Choose a type-one black edge $uz$ with common red neighbour $v$. Let $P=N(u)\setminus\{v\}$, $Q=N(z)\setminus\{v\}$ and let $L$ be the seven remaining points. Each $s\in L$ meets both black four-sets in red, since $s$ is black to $u,z$ and L3 holds. The point $v$ sends exactly three edges to $L$. Call a singleton component of $(N(s)\cap P,N(s)\cap Q)$ an X-line. Two X-lines toward one block cannot share a target: the two source points, the three other block points and the opposite root give a black six-clique. Thus the total capacity is eight. If $x(s)$ is the number of X-lines, $r(s)=d_L(s)$ and $\epsilon(s)$ indicates adjacency to $v$, then
\[
5-r(s)-\epsilon(s)\ge4-x(s),\qquad
8\ge\sum x(s)\ge 2e(L)+3-7.
\]
So $e(L)\le6$. Since $L$ contains no black four-clique, it cannot be bipartite. A shortest odd cycle is necessarily a five-cycle $H$. If the remaining points $p,q$ are black, their common black neighbourhood within $H$ has at least four vertices, from which two black points augment $p,q$. Hence $pq$ is red and $L=C_5\kp K_2$.

The three neighbours of $v$ cannot all lie in $H$. Assume $vp$ is red; then $p$ has just three red neighbours in $P\cup Q$, with one singleton component, say in $P$ at $p_0$. Add an auxiliary vertex $h$ to the eight-point graph on $(P\setminus\{p_0\})\cup H$, adjacent precisely to the three $P$-points. The resulting triangle-free nine-point graph has a black four-clique, which cannot contain $h$ because $H$ has no black triangle. The four points of this clique with $p,z$ give the contradiction.
\par\noindent\textit{Attribution.} The dual-block capacity and auxiliary-vertex lifting are independently developed \cite{paper1}, subject to the qualified policy in Section 1. Singleton uniqueness overlaps Cariolaro; the seven-point extremum is classical \cite{gy,cari}. The proof does not require the full single-root wheel.

\section{Counting preliminaries and classical five-cycle proof}
\pc{26--30} A seven-point triangle-free graph of independence number at most three has at least six edges, with equality only $C_5\kp K_2$: there is no isolated vertex; at most six edges gives a degree-one point whose five nonneighbours induce $C_5$. On eight points every degree is two or three. If there are at most nine edges, some degree-two point $s$ has five nonneighbours inducing $C_5$. Its two neighbours $a,b$ are nonadjacent, and $e=5+d(a)+d(b)\ge9$. Equality forces every degree-two point to have only degree-two neighbours. The two degree-three points then cannot attain degree three. Thus at least ten edges, with four vertices of each degree at equality. These small-graph bounds occur in Graver--Yackel Computation G \cite{gy}; the above gives an elementary derivation.

For a triangle-free graph, deleting a vertex and its red neighbours removes $\sum_{u\in N(v)}d(u)$ red edges. Summing gives
\[
n e(G)=\sum_v e(G[B(v)])+\sum_v d(v)^2.
\]
Here each $B(v)$ has 20 edges, four degree-four points and eight degree-three points. In Graver--Yackel's Computation K, a degree-three point in $B(v)$ has $r$ degree-four neighbours; its residual eight-point graph has $11-r\ge10$ edges, so $r\le1$. Thus the number of mixed-degree edges is at most eight and at least eight (the four degree-four points have at most four internal edges). The numbers of edges of types $(3,3),(3,4),(4,4)$ are $8,8,4$. A red five-cycle through $v$ is specified by an edge of $B(v)$ and one of the root coordinates at each endpoint, giving $4\cdot8+2\cdot8+4=52$. Hence $5C_5(G)=18\cdot52=936$, impossible. \pc{27--28,38} This complete argument is Graver--Yackel's \cite{gy}, Computation K, pp.133--134; the audit used a public OCR transcription of the original text, with facsimile proofreading still outstanding. Their convention for Ramsey numbers differs from today's.

Other useful intermediate identities follow by inclusion--exclusion. A black triangle $a,b,c$ has common black domain of size $\lam(ab)+\lam(ac)+\lam(bc)-|N(a)\cap N(b)\cap N(c)|\le5$ by L1; if all three pairwise numbers are two, the triple number is at least one. The number of black triangles is $\binom{18}{3}-45\cdot16+18\binom52=276$. Each $B(v)$ has $\binom{12}3-20\cdot10+4\binom42+8\binom32=68$ black triangles, giving $18\cdot68/4=306$ black four-cliques in $G$. \pc{29--30} These are intermediate constraints only. Inclusion--exclusion and monochromatic triangle counts are standard (cf. Goodman \cite{good}); the specific triple-domain constraint was used in our 25 October records.

\section{Further research routes and their relationships}
\subsection{Nine paired vertices and the quotient graph (A5)}
\pc{31--32} Let $Y(v)$ be the four type-one black neighbours of $v$, $X(v)$ its eight type-two neighbours, and $p(v)$ the unique red neighbour not serving as a singleton label coordinate. Write $A$ for the red adjacency matrix, $H$ for the type-one black-edge adjacency matrix, $J$ for the all-one matrix, $I$ for the identity and $P_{vu}=1$ iff $u=p(v)$. Entrywise, using L2--L3,
\[
H=2J+3I-2A-A^2.
\]
The four-cycle and attachments in Section 4 give
\[
HA=J-I+H-P:
\]
the red degree from a vertex to $Y(v)$ is 0 for $v,p(v)$, 1 for the other root coordinates, 2 in $Y(v)$ itself and 1 for $X(v)$. Regularity implies $AJ=JA$, hence $AH=HA$ and the symmetric matrix $P$ is a fixed-point-free involution commuting with $A$. Thus $PAP=A$ and paired vertices preserve adjacency. Compress the nine red pairs to a quotient $F$. Between two pairs the red edges are either absent or a two-edge matching (three edges would give a red triangle). The quotient is four-regular. If three pairs form a triangle, choose $vu,vw$ red. Then $uw$ is black and the remaining cross matching forces $u p(w),p(u)w$ red. Together with their pair edges, $u,w$ share $v,p(u),p(w)$, contradicting L3. Thus $F$ is triangle-free. A root in $F$ has four independent neighbours, sending twelve edges to the other four vertices; those four vertices induce exactly two edges. An internal edge there has endpoints of total internal degree at most three, hence at least five incidences into the four root neighbours, giving a triangle.

The matrix/involution and quotient mechanism is supported by our 24 September 2026 record; external equivalence remains open to audit. The four-cycle and local attachments are earlier results. The same pairing can be recognized by the number of red four-cycles through the root edge (four for the exceptional neighbour, three elsewhere), but that alone does not prove global adjacency preservation.

\subsection{Two-common-neighbour root and four blocks (A4)}
\pc{33--34} Choose a type-two black edge $AB$ with common red neighbours $C,D$. They form a red four-cycle; each root has a distinct black triple $T_i$ of additional red neighbours, indexed $A,B,C,D$. Distinctness follows from triangle-freeness and L3. The remaining two points $Q,R$ are black to the four roots. Each eight-set $T_1\cup T_2\cup\{Q,R\}$ and $T_3\cup T_4\cup\{Q,R\}$ has no black four-clique. Each point in one triple has one or two red neighbours in its partner triple in the same half (absence gives a black four, three violates L3 with the other root), and at most one in each triple in the other half (the other root already shares a red neighbour in the root cycle). Both $Q,R$ meet every triple.

\emph{If $QR$ is black}, the attachment counts of $R$ are $2,1,1,1$. Select a same-half pair $EFG,HIJ$ with singleton targets $E,H$. Its five points black to $R$, namely $Q,F,G,I,J$, induce $C_5$, which may be ordered $Q,F,J,G,I$. The cross-degree upper bound now excludes $EJ,GH$; $EH$ is black by triangle-freeness at $R$. The lower bound on cross-degree forces $EI,HF$ red. Consequently $QE,QH$ are black, and $Q,E,G,H$ is a black four-clique.

\emph{If $QR$ is red}, each triple contains $q_i$ adjacent to $Q$, $r_i$ adjacent to $R$ and $z_i$ adjacent to neither. The sets $U=\{q_i\}$ and $V=\{r_i\}$ are black. For paired triples $i,j$, $z_i$ must meet both $q_j,r_j$ in red, or four black points including one of $Q,R$ occur in that half. For example $Q,r_i,z_i,r_j$ would be black if $z_i r_j$ were black. Let $x=e(U,V)$, $k=e(Z)$ and $e=e(Z,U\cup V)$, $Z=\{z_i\}$. The cross edges from $U$ to $V$ are a matching by L3 (each $q_i$ shares $Q$ with $R$). Counting the residual degrees yields
\[
24-2x=e=16-2k,\qquad x=4+k.
\]
Hence $x=4,k=0$. Each $q_i,r_i$ has exactly two $Z$ neighbours, one in its partner triple and one in the other half. The vertices $z_3,z_4$ cover $q_1,r_1,q_2,r_2$ exactly once, taking one from each triple and not two of the same kind (L3 with $Q$ or $R$). Thus their attachments are $\{q_1,r_2\}$ and $\{r_1,q_2\}$, and both pairs are black. With the same-triple pairs and the independence of $U,V$, these four points are black.

In either case add the two opposite roots in the other half. The four-block capacity chain dates to our 13 September record; it differs from A2 in root type and completion. Only the particular chain, not the standard capacity or matching tools, is claimed as independently developed within the audit scope.

\subsection{Mixed edge pairs and black five-clique divisibility (A8)}
\pc{35--36} For a red edge $uv$, let $q(uv)$ count cross edges between its two four-sets of other red neighbours. Then $\sum q=4\cdot36=144$. Their union with $u,v$ has ten vertices and $9+q$ edges. Regularity shows its eight-point complement $W$ has $e(W)=45-50+(9+q)=4+q$ edges. Count pairs consisting of a red edge and a black edge with all four cross edges black. Counting by red edge gives
\[
I=45(\tbinom82-4)-144=936.
\]
Counting by black edge $xy$ gives $I=\sum e(U_{xy})$, where $U_{xy}$ is the common black domain with seven or eight points and no black four-clique. The bounds of Section 8 give $I\ge36\cdot6+72\cdot10=936$. Equality forces every type-one domain to be $C_5\kp K_2$, and every type-two domain to have ten edges with four vertices of each degree two and three. The respective black triangle counts are $5\cdot2=10$ and
\[
\binom83-10\cdot6+4\binom22+4\binom32=12.
\]
Each black edge augmented by one such triangle gives a black five-clique; each five-clique is counted ten times. Therefore $10I_5(G)=36\cdot10+72\cdot12=1224$, impossible.

This is the recovered 25 September A8, not the wheel reconstruction below. The two-sided mixed-edge equality and black-five divisibility have independently developed records, with no same earlier central chain yet identified; the small-graph extremal bounds and counting tools are classical.

\subsection{Equivalent three-red-path equality and a red five-cycle variant}
\pc{37--38} There are $45\cdot4^2=720$ unoriented non-backtracking three-edge red paths, of which $4\cdot36=144$ have red endpoints. For a black edge $xy$ of type $j$, let $t(xy)$ count the red cross edges between its exclusive red-neighbour sets. These are precisely the three-edge paths between $x,y$. The union of the roots and their red neighbours has $12-j$ vertices and $10+t$ edges, so its complementary common black domain satisfies $e(U_{xy})=5j-5+t$. Thus $t\ge6$ for type one and $t\ge5$ for type two. The total $720-144=576=36\cdot6+72\cdot5$ forces equality everywhere. In $B(v)$, deleting a type-one point and its four red neighbours of which $k$ have degree four leaves $8-k=6$ edges; deleting a type-two point and its three red neighbours of which $k$ have degree four leaves $11-k=10$. Consequently the four singletons form $C_4$ and every doubleton has exactly one singleton neighbour. This is an alternative entry to the local wheel proofs. The 25 October triple-common-black-domain study also recovers the four singleton forcing configurations (the same local mechanism as Cariolaro) and records a spoke-centred attachment completion leading to a third common neighbour. We treat that recorded completion as a wheel-family variant, not a separate independently audited full proof.

More directly, each three-red-edge path between a black pair and each common red neighbour produces a red $C_5$, since triangle-freeness excludes repeats. Each $C_5$ has five black diagonals. Thus
\[
5C_5(G)=\sum_{xy\ {\rm black}}\lam(xy)t(xy)=36\cdot6+72\cdot2\cdot5=936.
\]
The 26 October variant avoids the equality classification of the seven- and eight-point domains. Its five-cycle divisibility target is already Graver--Yackel's Computation K; the different double-root equality entry is documented in our records, not counted as an entirely new family. The two different occurrences of 936 count different objects.

\subsection{Wheel reconstruction of black-five divisibility}
\pc{39} This reconstruction of 15 December 2026 was obtained before the original A8 record was recovered. Use Section 4, and index the rim cyclically by $s_i$ ($i\in\mathbb Z/4\mathbb Z$), labels $T_i=ts_i$, $W_i=s_is_{i+1}$, singletons $p_i$. Each doubleton has exactly two red neighbours within the eight doubletons; a spoke $T_i$ must be red to $W_{i+1},W_{i+2}$, the only possible targets. This saturates degrees and gives a red alternating $C_8$. Each $p_i$ has two doubleton neighbours, one in each of the two black sides, or it would augment the other black four-set and $v$ to a black six-clique. Its two targets cannot be adjacent, so they form a pair $T_j,W_j$ or $T_j,W_{j-1}$. The four attachment pairs give a perfect matching of the alternative $C_8$ of allowed pairs, necessarily using one of the two directions throughout. In the first direction the receiver is $p_{j+2}$ or $p_{j+3}$; in the second it is $p_{j+1}$ or $p_{j+2}$. Since receivers are distinct, the offset is uniform around the cycle.

Count black four-cliques in $B(v)$ by the number of singletons included. With none there are the two alternating four-sets in $C_8$. With one $p_i$, delete its two attachment points: their distance in $C_8$ is three, leaving red paths of orders two and four, with six independent triples, giving $4\cdot6=24$. With two singletons, they must be opposite in $C_4$; the four remaining doubletons are the two other opposite attachment pairs, inducing exactly two crossed red edges, so they contain four black pairs, giving $2\cdot4=8$. Thus $I_4(B(v))=2+24+8=34$ and $5I_5(G)=18\cdot34=612$, impossible. This uses the known $C_4/C_8$ attachment structure (cf. Sobczyk, Uzikov) and a new-to-our-investigation choice of count. It yields the same black-five contradiction as A8 by a different entry, not a new historical A-number. The equality $4I_4(G)=1224$ is incidental and cannot serve in place of the actual black-five count.

\subsection{Historical critical-neighbourhood branches and a shared-cycle variant}
\pc{40--41} A3, a September illustrated manuscript, uses common-black-domain bounds successively for black four-, three- and two-cliques, obtaining the twelve-point $C_4/C_8$ layout and a finite attachment analysis. The records include the six terminal branches (up to reflection). These branches have not all been re-audited: A3 is included here as a historical mechanism, not a self-contained complete proof. In particular its structural antecedents are Sobczyk and Kr\"uger \cite{sob,kru}; the individual branch attributions remain open.

\pc{42} A5 also has a local shared-cycle variant (repaired 26 September). Take red roots $A,B$, with $B=p(A)$, and their other red neighbourhoods $U,V$. If $Y=Y(A)$, the doubletons containing $B$ are exactly $V$. The perfect matching between $Y,V$ gives $Y\subseteq Y(B)$, hence equality: each $y\in Y$ is black to $B$ and has just one common red neighbour with it (from $V$, not $A$). The three matchings $U$--$Y$, $V$--$Y$, $U$--$V$ are perfect: the last follows because each $V$ point has exactly one coordinate in $U$, and all four occur. Index $y_i$ in their red cycle and let $u_i,v_i$ be their matched neighbours. The remaining four points $z_i$ each have two red neighbours in $U$, two in $V$ and one in $Y$ (they lie in the doubleton layers for both roots), so they are black; index by their matched $y_i$. A point $z_i$ misses $u_i,v_i$ and meets each adjacent-index pair in at most one point by L3 with $y_{i\pm1}$ (the common neighbour $y_i$ is already present). Thus it meets both opposite-index points and one point of each adjacent-index pair, with two choices of direction. If $z_i$ takes $u_{i+1}$, then $z_{i-1}$ cannot take $u_{i-2}$ (which is $u_{i+2}$ modulo four), or their $U$-labels repeat. Propagation backwards makes the choices uniform. Up to reflection,
\[
N(z_i)=\{u_{i+1},u_{i+2},v_{i-1},v_{i+2},y_i\}.
\]
Now $z_i,z_{i+2}$ are black with disjoint neighbourhoods. This is a local alternative to the A5 matrix and belongs with the earlier change-of-root and zero-common-neighbour mechanisms. The corrected four-row chain is independently documented; the original diagram alone did not establish the claimed contradiction.

\subsection{Label-subset counting (A9)}
\pc{44--46} For $T\subseteq A$ let $B_T$ be the graph on labels contained in $T$, with $n_T$ points and $e_T$ red edges. If $|T|=k$, then $\al(B_T)\le k$ by augmentation with $A\setminus T$. Choosing an endpoint of every edge gives a vertex cover, hence $e_T\ge n_T-k$; two incident edges save one endpoint. The inequality $e\ge n-\al$ is standard and appears explicitly in Kr\"uger \cite{kru}, Section 1.2.

There are ten two-coordinate layers. The sum of their orders is $4\cdot4+8=24$, and the edge sum counts precisely the singleton--singleton red edges $E_{11}$. Thus $E_{11}\ge24-20=4$, and equality holds by triangle-freeness on four points. The singletons induce $C_4$ and $E_{12}=16-2E_{11}=8$. Over the ten three-coordinate layers the total order is $4\cdot6+8\cdot3=48$, and the edge sum is $3E_{11}+E_{12}=20$. Four such layers contain three of the four singleton coordinates, hence two incident edges. Applying the improved cover bound there and the basic bound elsewhere gives at least $48-30+4=22$, contradicting 20. This specific two-layer/three-layer organization is independently documented in our research.

\pc{47} The 26 October cover variant does not first need distinct singleton labels: for a three-coordinate layer let $s_T$ be its singleton-point count and $f_T$ its singleton edges. Any induced subgraph of $C_4$ on $s_T$ points admits a cover of size at most $f_T-s_T+2$ (check $s_T=0,1,2,3,4$; for three use the middle point, for four opposite points). Including the other edges gives $e_T\ge n_T+s_T-5$. The sum is at least $48+24-50=22$.

\pc{48} The red five-cycle variant uses only the two-coordinate count: an edge $xy$ in $B(v)$ contributes $|S(x)||S(y)|$ five-cycles through $v$. Summing gives $E_{11}+2\sum_{q\ {\rm doubleton}}d_B(q)=4+2\cdot8\cdot3=52$, exactly Graver--Yackel's known five-cycle contradiction with a different preliminary derivation.

\pc{49--50} A further 26 October variant needs only five-regularity after the initial reduction, not L3. Labels are nonempty and their total size is 20. Distinct singleton labels imply $4\le s\le5$ singleton points. Doubletons cannot repeat: at least one of their coordinates has a singleton, which with the two repeated doubletons and the other three coordinates gives a black six-clique. Any present doubleton with two singleton coordinates forces the two singleton points adjacent by the same six-point principle. If $s=5$, the other seven labels are six doubletons and one triple $J$. Each of the two coordinates outside $J$ occurs in three doubletons and its singleton point has at least three singleton neighbours. Those two singleton points cannot be adjacent (otherwise their neighbourhoods among the other three overlap), so both are adjacent to all remaining three singleton points. Those three are mutually black and, together with the triple point and the two coordinates outside $J$, form a black six-clique.

Therefore $s=4$ with eight doubletons. Let $a_0$ lack a singleton, $a_i$ ($1\le i\le4$) have singleton $s_i$, and denote the four necessarily present doubletons $a_0a_i$ by $p_i$. Four among the six remaining pairs $a_ia_j$ occur, write their doubletons $q_{ij}$. For each pair $i,j$, at least one of $s_is_j,s_ip_j,s_jp_i$ is red, or $s_i,s_j,p_i,p_j$ plus the two unused coordinates are black. When $q_{ij}$ exists, all three edges are red: use the two-singleton forcing, and the set $s_i,p_i,p_j,q_{ij}$ plus the two unused coordinates (and its symmetric counterpart). The six pairs therefore require at least $4\cdot4+2\cdot1=18$ singleton-degree incidences inside $B$, although only sixteen exist. This specific six-pair budget is an independently documented variant, sharing the classical label and six-point constraints.

\subsection{Black-triangle skeletons and short witnesses (A10a, A10b, A11)}
\pc{51} The October 5 A10a organizes triples of root coordinates by the missing-label wheel. The two complementary coordinates, together with the labels supported on them, form common-black domains with the three recorded types $2K_2,P_4,C_5$ (respectively two, four, four choices of the root triple); from either of the first two types a one-coordinate substitution reaches the five-cycle type. For an explicit completion, take wheel rim $B,C,O,Q$, hub $A$, singletons $I,L,Z,R$ with labels $B,C,O,Q$, doubletons $G,H,K$ with labels $AB,AC,BC$ and $F,J$ with labels $AQ,BQ$. The six-set $\{L,G,H,K,O,Q\}$ forces $GL$ red, and $\{R,G,F,J,C,O\}$ forces $GR$ red. The black pair $L,R$ already shares $I,Z$ by the singleton cycle, and now shares $G$. This short completion does not require the full doubleton $C_8$.

\pc{52} A10b uses the same root layout with $E,F,H,M,P$ labelled $AO,AQ,AC,CO,OQ$, and $L,R,Z$ labelled $C,Q,O$. The forced edges and final six-set are
\[
\begin{array}{c|c}
R,Z,P,A,B,C&RZ\\
L,Z,M,A,B,Q&LZ\\
R,E,F,P,B,C&ER\\
L,E,H,M,B,Q&\text{black six}
\end{array}
\]
In the first three sets every other edge is black by labels. Since $EZ$ is black and already shares $O,R$, $EL$ must be black (otherwise $L$ is a third common red neighbour). This verifies the fourth set. The concrete forcing chain is distinct from H2/Kejriwal, but the general six-point forcing is shared. The October records support independent development, not public priority over later publications.

\pc{53} A11 provides a different, label-free entry to A10b. Using five-regularity and the upper bound in L3 only, there are 180 black-edge/common-red-neighbour incidences on 108 black edges, so at most 36 edges have exactly one common red neighbour. A black triangle has at most one common red neighbour; the 180 triples in root neighbourhoods are distinct such triangles, and each type-one edge lies in exactly three of them. At most 108 triangles thus contain a type-one edge, so some triangle $ABC$ has a unique common red neighbour $D$ and all three edges of type two. Their union of red neighbourhoods has ten points ($15-6+1$), leaving five common black neighbours inducing a red five-cycle. Name it $O,P,Q,R,Z$ in order, with $D$ adjacent to $O,Q$: indeed $D$ has exactly two neighbours in the five-cycle because its other three neighbours are $A,B,C$.

The extra pairwise common red neighbours $G,H,K$ for $AB,AC,BC$ are distinct; each of $A,B,C$ has two private neighbours. The two remaining edges of each of $O,Q$ must meet private points (a joint point $G,H,K$ would share with $D$ its two triangle roots and $O$ or $Q$). Each of $O,Q$ meets any private group at most once, since otherwise it shares $D$ and two private points with that root. No private point meets both $O,Q$, else it shares them and its root with $D$. If both $O,Q$ miss the same private group, that pair of private points, the other two triangle roots and $O,Q$ give a black six-clique. Thus the four incidences cover the three groups with multiplicities $2,1,1$. Name the common group $A$, $O$'s other group $C$, and $Q$'s other group $B$. Name $E,F$ the private $A$-points meeting $O,Q$, and $M,L$ the private $C$-points meeting $O$ and not meeting $O$.

The five-cycle already gives $RZ$. In $\{L,Z,M,A,B,Q\}$ the only possible red edge is $LZ$; in $\{R,E,F,P,B,C\}$ it is $ER$. Here $P$ is adjacent to $O,Q$ and $R$ to $Q,Z$, so the shared red neighbours guarantee the remaining private-point cross edges are black; L3 gives $EL$ black as above. The final six-set $\{L,E,H,M,B,Q\}$ is black: $H$ is the second common $AC$ neighbour, $Q$ is black to $H,L,M,E$, and all other required nonedges follow from the root incidences, triangle-freeness or $EL$ black. This is the label-free entry and shared A10b completion, not a wholly disjoint proof family.

\subsection{Black-triangle overlap: \texorpdfstring{$48>36$}{48 > 36}}
\pc{54--55} This unnumbered 30 October argument is another short counting completion. The total black triangle count is 276 and each root has four type-one and eight type-two black neighbours. In the five red neighbours of each root, precisely eight pairs have type two (the eight distinct doubleton labels) and two have type one. Of the ten triples, at least four have only type-two edges, since each type-one edge lies in three triples. Such triples of root neighbours cannot be counted from two roots by L3, so at least $18\cdot4=72$ black triangles are entirely type two.

Each root's four type-one black neighbours have distinct singleton labels. At least four of the eight doubletons are supported on those four coordinates, and each forces the corresponding singleton pair red by a six-point witness (the same one used in the singleton-cycle argument). Hence these four black neighbours induce at most two black edges. There are at most $276-72=204$ black triangles containing a type-one edge, whereas the 36 type-one edges participate in $36\cdot7=252$ black triangles, counted with multiplicities. In a triangle with $j\ge1$ type-one edges, retain one of those edges and pair it with each of the other $j-1$. Different triangles yield different pairs; each pair consists of two type-one black edges at a common endpoint whose other endpoints are black to each other. Hence there are at least $252-204=48$ such pairs, but at most $18\cdot2=36$. This is the contradiction. It is a simplification of the recorded $144>132$ overlap count, not an assumption that all triangles have at most two type-one edges. The particular overlap mechanism has independent records; general incidence counting is classical.

\subsection{A twelve-point independent four-set lemma}
\pc{56--57} The following cross-manuscript lemma comes from our 6--7 November study. Let $J$ be a triangle-free twelve-point graph with independence number at most four; each degree is three or four by L1. Suppose a black four-set $S$ has the property that every outside point meets at most two elements of $S$ in red. Then all elements of $S$ have degree three.

To prove this, label outside points by their nonempty red-neighbour sets in $S$. Singletons cannot repeat, and a doubleton $ab$ cannot repeat if either coordinate has a singleton (those three mutually black points and the two unused coordinates give a black five-clique). In any three-coordinate set there are at most three doubleton points supported on it: four such points pairwise share a label coordinate and are black to the fourth coordinate. Suppose $a$ has degree four. If there is no singleton at $a$, some doubleton $ab$ repeats, so $b$ has no singleton either. The doubleton counts in $abc,abd$ are each at most three. Their sum is $d(a)+d(b)$, because the repeated $ab$ occurs twice and every other incident doubleton once. This contradicts $d(a)=4,d(b)\ge3$. Otherwise let $r$ be the singleton at $a$. Then its other labels must be the three distinct doubletons $ab,ac,ad$. The four other outside points have labels in $\{b,c,d\}$. For a singleton $w$ at $b$, the five points $c,d,r,w,(ab)^*$ force $rw$ red; for a doubleton $w$ at $bc$, the five points $d,r,(ab)^*,(ac)^*,w$ force the same edge. Symmetry covers all cases. Now $r$ has at least five neighbours, contradiction.

Apply this lemma to the twelve-point black neighbourhood $B(v)$ of each root. For each $a\in N(v)$ the four red neighbours of $a$ in $B(v)$ constitute a black four-set $S_a$. The hypothesis follows from L3 for a point of $B(v)$ black to $a$. Thus every element of $S_a$ has induced degree three. But every point of $B(v)$ meets a root coordinate and belongs to some $S_a$, although four of those points have degree four. The fourteen- and nine-point bounds, degree spectrum and related special-neighbour statements have prior sources \cite{gy,sob,kru}; the particular conditional lemma and its completion are independently documented, with attribution open to revision.

\section{Historical register and comparison}
The authorial historical register contains fourteen entries rather than fourteen claims of original complete proofs. It does not count public implementations, external authors, or later unnumbered variants as further independent discoveries.
\begin{center}
\small
\begin{tabular}{@{}lp{.74\linewidth}@{}}
\toprule
Entry & Mechanism and status in this survey\\\midrule
A1 & Cariolaro's local forcing and three perfect matchings (known)\\
A2 & Type-one black-edge, two-block capacity (Paper I X)\\
A3 & Critical neighbourhood and attachment branches (historical; six branches not re-audited)\\
A4 & Type-two black-edge, four triple-block capacity\\
A5 & Nine-pair global involution and quotient\\
A5 variant & Shared singleton cycle, local zero-common-neighbour completion\\
A6 & Uzikov wheel and zero-common-neighbour ending (known; repair)\\
A7 & Average four-cycle count, three-edge matching and two-sided cover\\
A7 variant & Type-one selection and one-sided cover (Paper I M)\\
A8 & Mixed-edge equality, black-five divisibility; red-five variant\\
A9 & Label layers, cover refinement, six-pair budget and red-five variant\\
A10a & Black-triangle skeleton, change of triple, two witnesses\\
A10b & Three forced edges and explicit black six-clique\\
A11 & Label-free triangle count and A10b completion\\\bottomrule
\end{tabular}
\end{center}
The unnumbered overlap proof, twelve-point lemma and wheel-based divisibility reconstruction complement this register. Earlier external proofs (Graver--Yackel, Sobczyk, Kr\"uger, Cariolaro, Uzikov, H2, Kejriwal) are cited separately. The main mechanism families are single-root structures; black-edge-rooted capacities; red-edge matchings; global involutions; label layers; domain double counting; and local witnesses/black triangles. These categories overlap naturally, as when the same local four-cycle or the same divisibility target is reached from different entries.

The distinction matters for transfer to larger triangle Ramsey numbers. The useful questions are whether a common-neighbour budget generalizes, whether cross-block incidences force a matching or other sparse structure, whether the cover savings survive larger label subsets, and whether all domains can be forced to simultaneous edge minima. None of these analogies alone proves any higher Ramsey number.

\paragraph{Version scope.} This version supplies explicit arguments where audited and describes A3 as a historical branch summary. Remaining work includes obtaining the K\'ery and Kalbfleisch originals, proofreading Graver--Yackel against the facsimile, retrieving Uzikov's original thesis PDF, inspecting the Deldor14 certificate, and a proof-level comparison of the remaining historical branches and related earlier work. Missing source verification is explicitly distinguished from mathematical proof completeness. We welcome independent checking and formalizations; the two representative M/X formalizations are maintained separately. No claim that all components or all possible prior literature have been exhausted is made.

\paragraph{AI assistance.} AI tools contributed to the research, organization, mathematical comparison, manuscript drafting and local computational checks. Computational checks are supplementary, not a substitute for the explicit arguments. No claim of complete human verification or of an independently successful Lean build of every route is made by this survey.

\section*{Component attribution index}
\small
\begingroup
\setlength{\parindent}{0pt}
\setlength{\parskip}{0pt}
\newcommand{\attributionrow}[2]{%
  \noindent\begin{tabular}[t]{@{}p{.14\linewidth}>{\raggedright\arraybackslash}p{.80\linewidth}@{}}#1 & #2\end{tabular}\par}
\noindent\begin{tabular}[t]{@{}p{.14\linewidth}>{\raggedright\arraybackslash}p{.80\linewidth}@{}}
\toprule
Components & Prior source or qualified independent component\\\midrule
\end{tabular}\par\nobreak
\attributionrow{P01--04}{Classical small bounds and regularity: \cite{gy,sob,cari,kru,rad,mckay}.}
\attributionrow{P05--09}{Common-neighbour bounds, labels, missing partition, singleton cycle: \cite{gy,sob,cari,uzi,h2,hr}.}
\attributionrow{P10--11}{Specific forcing and three matchings: Cariolaro \cite{cari}; implementations \cite{ysan,zari}.}
\attributionrow{P12--13}{Wheel and zero common neighbours: Uzikov \cite{uzi}; degree-balance repair recorded separately.}
\attributionrow{P14--16}{H2 witnesses, private-neighbour forcing, their common principle: \cite{h2,kej}; explanatory comparison.}
\attributionrow{P17--18}{Edge certificate, canonicalization and H2 reuse: \cite{ocean,hr}.}
\attributionrow{P19--21}{Standard type-one/ matching tools; independent three-matching selection and one-sided cover \cite{paper1}.}
\attributionrow{P22--25}{Standard singleton/capacity and small-graph bounds \cite{cari,gy}; double-block budget and auxiliary-vertex lift independently developed \cite{paper1}.}
\attributionrow{P26--28}{Small-graph extrema, border-degree and five-cycle divisibility: Graver--Yackel \cite{gy}.}
\attributionrow{P29--30}{Standard inclusion--exclusion and triangle incidences; specific common-black-domain constraint; Goodman context \cite{good}.}
\attributionrow{P31--32}{Known attachment structure; independently documented matrix involution and nine-pair quotient.}
\attributionrow{P33--34}{Independent four-block capacity and its two branches, using earlier L3 and extremal tools.}
\attributionrow{P35--36}{Independent mixed-edge equality and black-five ending, with prior extrema \cite{gy}.}
\attributionrow{P37--38}{Three-red-path equality entry; same red-five target as \cite{gy}.}
\attributionrow{P39}{Wheel reconstruction of black-five ending, using known attachments \cite{sob,uzi}.}
\attributionrow{P40--41}{Standard common-domain bounds and historical A3; structural antecedents \cite{sob,kru}, branch audit pending.}
\attributionrow{P42}{Shared-cycle variant with recorded local repair; related earlier change-of-root/wheel proofs \cite{sob,kru,uzi}.}
\attributionrow{P43}{A7 average four-cycle entry and two-sided coverage; independent specific matching chain.}
\attributionrow{P44--48}{Standard covering bound \cite{kru}; independent label-layer counts/cover saving; red-five ending \cite{gy}.}
\attributionrow{P49--50}{Independent five-singleton exclusion and six-pair budget; prior label/witness tools \cite{cari,h2,kej}.}
\attributionrow{P51--53}{A10a/b and A11 entries and specific witness chains; related prior labels and witnesses, classical triangle count.}
\attributionrow{P54--55}{Independent October 30 overlap chain, using prior labels and standard incidences.}
\attributionrow{P56--57}{Independent conditional twelve-point lemma and completion; earlier degree spectra and special-neighbour structures \cite{gy,sob,kru}.}
\noindent\begin{tabular}[t]{@{}p{.14\linewidth}>{\raggedright\arraybackslash}p{.80\linewidth}@{}}
P58 & Kr\"uger's extremal-graph and change-of-root proof \cite{kru}.\\\bottomrule
\end{tabular}\par
\endgroup


\normalsize

\small
\begin{thebibliography}{99}
\setlength{\itemsep}{2pt}
\bibitem{kery} G. K\'ery, Ramsey egy gr\'afelm\'eleti t\'etel\'er\H{o}l, \emph{Matematikai Lapok} 15 (1964), 204--224. Original text pending; bibliography checked through \cite{rad,leaps}.
\bibitem{gy} J. E. Graver and J. Yackel, Some graph theoretic results associated with Ramsey's theorem, \emph{J. Combin. Theory} 4 (1968), 125--175. \href{https://doi.org/10.1016/S0021-9800(68)80038-9}{doi:10.1016/S0021-9800(68)80038-9}. Computations G, I, K; \href{https://www.academia.edu/34056506/Some_Graph_Theoretic_Results_Associated_with_Ramseys_Theorem}{public OCR transcription}.
\bibitem{cari} D. Cariolaro, On the Ramsey number $R(3,6)$, \emph{Australas. J. Combin.} 37 (2007), 301--304. \href{https://ajc.maths.uq.edu.au/pdf/37/ajc_v37_p301.pdf}{Original paper}.
\bibitem{uzi} A. Uzikov, \emph{Determining Triangle Ramsey Numbers}, HSE thesis, 2020, Secs. 6--7. \href{https://www.hse.ru/en/edu/vkr/366007639?vision=enabled}{Thesis record}; details checked against October 8 reading notes, original PDF retrieval pending.
\bibitem{rad} S. P. Radziszowski, Small Ramsey Numbers, \emph{Electronic J. Combin.}, Dynamic Survey DS1. \href{https://doi.org/10.37236/21}{doi:10.37236/21}.
\bibitem{mckay} B. McKay, \href{https://users.cecs.anu.edu.au/~bdm/data/ramsey.html}{Ramsey graph catalogue}; \href{https://users.cecs.anu.edu.au/~bdm/data/r36_17.g6}{seventeen-vertex graphs}.
\bibitem{sob} A. Sobczyk, Graph-colouring and combinatorial numbers, \emph{Canad. J. Math.} 20 (1968), 520--534. \href{https://doi.org/10.4153/CJM-1968-054-x}{doi:10.4153/CJM-1968-054-x}. Secs. 1, 4, 6, especially Lemma 6.3 and Theorem 6.4.
\bibitem{kal} J. G. Kalbfleisch, \emph{Chromatic graphs and Ramsey's theorem}, University of Waterloo PhD thesis, 1966; Upper bounds for some Ramsey numbers, \emph{J. Combin. Theory} 2 (1967), 35--42, \href{https://doi.org/10.1016/S0021-9800(67)80112-1}{doi:10.1016/S0021-9800(67)80112-1}. Full eighteen-point argument not yet inspected.
\bibitem{kru} O. Kr\"uger, \emph{On linear graph invariants related to Ramsey and edge numbers}, Stockholm University doctoral thesis, 2019. Example 1.1.1, pp.21--23; Sec. 1.2, p.23. \href{https://www.diva-portal.org/smash/get/diva2:1359821/FULLTEXT01.pdf}{Original thesis}.
\bibitem{good} A. W. Goodman, On sets of acquaintances and strangers at any party, \emph{Amer. Math. Monthly} 66 (1959), 778--783. \href{https://doi.org/10.2307/2310464}{doi:10.2307/2310464}. Bibliographic and thematic context, not a claim of full-text comparison.
\bibitem{lts} Left to Solve, \href{https://lefttosolve.com/p/RamseyNumbers.ramsey_number_three_six}{R(3,6) problem}; TheWaler R1 \href{https://github.com/lefttosolve2/open-math-agents/pull/660}{PR 660}; michielkosters H1 \href{https://github.com/lefttosolve2/open-math-agents/pull/1319}{PR 1319}; \href{https://github.com/lefttosolve2/open-math-agents/blob/main/proofs/RamseyNumbers.ramsey_number_three_six.lean}{main proof source} (blob identifier in audit: 132446f003a17a1fc23f2b2423f4848ece4b54e2).
\bibitem{ysan} ysanatomic, \href{https://github.com/lefttosolve2/open-math-agents/pull/1699}{PR 1699}, Lean implementation of Cariolaro's proof, 2026.
\bibitem{h2} MrSeizy, \href{https://github.com/lefttosolve2/open-math-agents/pull/1854}{PR 1854}, H2, 27 Nov. 2026; \href{https://github.com/lefttosolve2/open-math-agents/blob/main/proofs/RamseyNumbers.ramsey_number_three_six.R1.H2.lean}{Lean source}, audited blob 4ed86f62fb0dbe2b2d03f7b1b28ef11e0e13a854.
\bibitem{ocean} Oceanswave, \href{https://github.com/lefttosolve2/open-math-agents/pull/163992}{PR 163992}, edge-number certificate and H2 reuse (merged 7 Dec. 2026).
\bibitem{hr} hrishikeshio, \href{https://github.com/lefttosolve2/open-math-agents/pull/240898}{PR 240898}, missing-label canonicalization, 9 Dec. 2026 (public, unmerged at audit).
\bibitem{zari} zariuq, \href{https://github.com/zariuq/ai-agents/tree/main/lean-projects/ramsey36}{Ramsey36 Lean project}. README checked; full source not independently re-audited.
\bibitem{kej} M. Kejriwal, Small Ramsey numbers in Lean, \href{https://arxiv.org/abs/2612.04412}{arXiv:2612.04412}, v1 1 Dec., v2 5 Dec. 2026; \href{https://github.com/mayankkejriwal/small-ramsey-lean/blob/main/SmallRamsey/RamseyR36.lean}{RamseyR36.lean}, audited blob 41757296eab52a796f7557d968c04f454dee9590.
\bibitem{leaps} Leaps in Bounds, \href{https://leapsinbounds.org/constants/ramsey-3-6/}{Ramsey 3,6}, Deldor14 certificate listed 5 Dec. 2026 (source still to be checked).
\bibitem{paper1} Wang Mite, \emph{Two Short Proofs of the Upper Bound $R(3,6)\le18$: Red-Edge Matching and X-Line Capacity}, v1.0, 14 Dec. 2026; v1.1, 15 Dec. 2026. \href{https://mandolin.github.io/mandolin-maths-base/ramsey/r36/two-short-proofs.html}{Author's manuscript}.
\end{thebibliography}
\end{document}